\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=20mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{HTML}{174E78}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\hypersetup{
    pdftitle={The average degree threshold for regular subgraphs},
    pdfauthor={Lanchao Wang and Xiaolin Wang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{claim}{Claim}
\newtheorem{lemma}[theorem]{Lemma}
\title{\textbf{Regular subgraphs at every density: a complete solution}}

\author{
Xiaolin Wang\thanks{Corresponding author. School of Mathematics and Statistics,
Fuzhou University, Fuzhou 350108, P.R. China.
Email: \href{mailto:xiaolinw92@163.com}{xiaolinw92@163.com}.}
}

\date{}

\begin{document}

\maketitle

\begin{abstract}

In 1975, Erd\H{o}s and Sauer asked, for each fixed integer
$r\ge 3$, to determine the maximum average degree $d(r,n)$
of an $n$-vertex graph containing no $r$-regular subgraph.
R\"odl and Wysocka later extended this problem to the
case where $r$ may grow with $n$.
Recently, Chakraborti, Janzer, Methuku and Montgomery
obtained asymptotically tight bounds for almost the entire range
of $r$ and proposed a conjecture for the remaining range.

In this paper, we resolve their conjecture by proving that
\(
d(r,n)=\Theta\left(r^2\log{(\log n}/{r})\right)
\)
for all positive integers $n$ and $r$ with
$3\le r\le\frac12\log n$.
This completes the determination of the asymptotic order
of $d(r,n)$ over the full range of $r$.

The  lower bound follows from the corresponding result of Chakraborti, Janzer, Methuku and Montgomery. 
For the upper bound, we overcome the main obstacle in
the previous approach by retaining extra candidate leaves
at each star centre and fixing their choice only after
counting families of vertex-disjoint stars.
\end{abstract}

\section{Introduction}

The existence of regular subgraphs is a fundamental topic in
extremal graph theory. Regular subgraphs play an important role
in graph decompositions and subgraph embedding problems.
In 1975, Erd\H{o}s and Sauer~\cite{E} asked how large the
average degree of an $n$-vertex graph can be if it contains no
$r$-regular subgraph, where $r$ is fixed. Write $d(r,n)$ for the
maximum average degree of an $n$-vertex graph containing no 
$r$-regular subgraph. Clearly, $d(1,n)=0$
and $d(2,n)=2(n-1)/n$. Hence, we may restrict our attention to $r\ge3$.

An important step was the algebraic method of
Alon, Friedland and Kalai~\cite{AFK}, which finds regular subgraphs
when the average degree is sufficiently close to the maximum degree.
In 1985, Pyber~\cite{P} used this method to prove that
$d(r,n)\le 32r^2\log n$ for $n\ge2$.

One might hope that a constant average degree would suffice for every
fixed $r$. However, in 1995, Pyber, R\"odl and Szemer\'edi~\cite{PRS}
constructed graphs with average degree $\Omega(\log\log n)$ that
contain no $r$-regular subgraph for any $r\ge3$. They also proved
that, for every fixed $r\ge3$, there is a constant $C_r$ such that
every graph of maximum degree $\Delta\ge3$ and average degree at least
$C_r\log\Delta$ contains an $r$-regular subgraph. 

 R\"odl and Wysocka~\cite{RW} later extended the
Erd\H{o}s--Sauer problem to the full range of $r$,
asking how $d(r,n)$ depends on both $r$ and $n$. They also studied the degree of regular subgraphs in dense
graphs. In particular, they proved that, for every fixed
$0<\gamma<1$, an $n$-vertex graph of average degree at least
$\gamma n$ contains a regular subgraph of degree at least
$c\gamma^3 n$, where $c>0$ is an absolute constant. Here the degree
of the regular subgraph is not prescribed in advance.

For fixed $r$, the upper bound of $d(r,n)$ was
improved by Janzer and Sudakov~\cite{JS} in 2023.
They proved that, for every fixed $r\ge3$, there is a constant
$C_r$ such that every graph of maximum degree $\Delta\ge3$ and
average degree at least $C_r\log\log\Delta$ contains an
$r$-regular subgraph. Together with the construction of
Pyber, R\"odl and Szemer\'edi, this gives
\(
d(r,n)=\Theta_r(\log\log n)
\)
for every fixed $r\ge3$.
Related problems have also been studied in random
graphs~\cite{BKV,PVW,CM,MMP} and
hypergraphs~\cite{MV,HK,DHL,KK,Kim,JST}.

Recently, Chakraborti, Janzer, Methuku and Montgomery~\cite{CJMM}
made substantial progress on determining $d(r,n)$ over the full range
of $r$.

\begin{theorem}[\cite{CJMM}]
\label{previous}
For $3\le r\le n/2$, we have:
\[
\begin{cases}
 d(r,n)=\Theta(r\log(n/r)),
 &\text{for }~\tfrac12\log n\le r\le n/2,\\[3pt]
 \displaystyle\Omega\!\left(r^2\log\frac{\log n}{r}\right)
 \le d(r,n)\le O(r^2\log\log n),
 &\text{for }~3\le r<\tfrac12\log n.
\end{cases}
\]
\end{theorem}

For $n/2<r<n$, the trivial upper bound $d(r,n)\le n-1$ and the lower bound given by the disjoint union of $K_r$ and $n-r$ isolated vertices yield $d(r,n)=\Theta(n)$.
Thus it remains to determine the order of $d(r,n)$ 
for $3\le r<\frac12\log n$.
Chakraborti, Janzer, Methuku and Montgomery~\cite{CJMM}
conjectured that their lower bound is sharp throughout
$3\le r\le\frac12\log n$. We resolve this conjecture by proving the following theorem. Write $\bar d(G)$ for the average degree of a graph $G$. 

\begin{theorem}\label{main}
There is an absolute constant $C>0$ such that, for all positive
integers $n$ and $r$ with $3\le r\le\frac12\log n$, every
$n$-vertex graph $G$ with 
\(\bar d(G)\ge 
Cr^2\log\left({\log n}/{r}\right)
\)
contains an $r$-regular subgraph.
\end{theorem}

Combining Theorems~\ref{previous} and~\ref{main}, we obtain
\(
d(r,n)=\Theta\left(
r^2\log({\log n}/{r})
\right)
\)
 for $3\le r\le\frac12\log n$. This completes the determination of the asymptotic order
of $d(r,n)$ over the full range of $r$.
\medskip

We follow the strategy of Chakraborti, Janzer, Methuku and
Montgomery~\cite{CJMM} by reducing the problem to bipartite
graphs with unequal part sizes.
Starting from a graph $G$ containing
no $r$-regular subgraph, we first find
a bipartite subgraph in which the minimum degree in the larger part
is at least $\bar d(G)/4$. We then repeatedly find a bipartite subgraph
in which the ratio of the sizes of the two parts increases,
while the minimum degree on the larger side decreases only
slightly. Since this ratio cannot exceed $n$, controlling
the total loss in the minimum degree during these reductions
yields the desired upper bound on the average degree.

The main difference from the proof in~\cite{CJMM} lies
in how we construct and count families of vertex-disjoint
stars. In their approach, the $r$ leaves of each star
are fixed in advance, so a star can no longer be selected
once any of its leaves has been used. In contrast, we
retain $2r$ candidate leaves at each centre and choose
$r$ of them when selecting a star. Thus, even if some
of the candidate leaves have already been used, the star
may still be selected by choosing its leaves among the
unused ones. This allows us to increase the number of vertex-disjoint
stars in each family by a factor of order $r$. Although the same centre may have different sets
of leaves in different families, an averaging argument
allows us to fix the leaves at each centre while
preserving sufficiently many families. The resulting
counting bound enables us to apply the sunflower lemma
at the required density.

Before proving Theorem~\ref{main}, we  recall two results that will be used in the proof.

\begin{lemma}[{\cite{CJMM}}]
\label{lem:biregular}
There is an absolute constant $c>0$ with the following property.
Let $H$ be a bipartite graph with parts $X$ and $Y$ satisfying $|Y|\ge |X|>0$.
Suppose that $d_H(y)=s$ for every $y\in Y$ and
$d_H(x)\le \lambda e(H)/|X|$ for every $x\in X$,
where $\lambda\ge s\ge2$.
Then $H$ contains an $r$-regular subgraph for every positive
integer $r\le cs/\log\lambda$.
\end{lemma}

\begin{lemma}[{Sunflower lemma~\cite{ALWZ,Rao}}]
\label{lem:sunflower}
There is an absolute constant $\alpha>0$ such that,
for all integers $r\ge2$ and $t\ge1$, every family of more
than $(\alpha r\log(rt))^t$ sets of size $t$ contains
distinct members $F_1,\ldots,F_r$ with
$F_i\cap F_j=S$ for some set $S$ and all $i\ne j$.
\end{lemma}

\section{Proof of Theorem~\ref{main}}

Throughout the proof, let $G$ be a nonempty $n$-vertex graph containing
no $r$-regular subgraph, where $3\le r\le\frac12\log n$.
 Our goal is to prove that \(
\bar d(G)=O\left(
r^2\log({\log n}/{r})
\right)
\).
For two disjoint vertex sets $A,B\subseteq V(G)$, let
$G[A,B]$ denote the bipartite graph with parts $A$ and $B$
whose edges are all the edges of $G$ between $A$ and $B$.
For every real number $D\ge1$, define
\[
f(D)=
\max_{\substack{A,B\subseteq V(G),\ A\cap B=\emptyset\\
                |B|\ge D|A|>0}}
\min_{v\in B}d_{G[A,B]}(v),
\]
where $f(D)=0$ if no such pair of vertex sets exists.
Thus,  $f(D)=0$ whenever $D>n$. By definition, $f(D)$ is non-increasing in $D$. 

We claim that  $\bar d(G)\le4f(1)$.
A maximum cut of $G$ yields a bipartite subgraph with average degree at
least $\bar d(G)/2$.
Successively deleting  vertices of degree less than
$\bar d(G)/4$ from this subgraph produces a  bipartite
subgraph of minimum degree at least $\bar d(G)/4$.
Taking its larger part as $B$ and its smaller part as $A$,
we have $|B|\ge |A|>0$ and every vertex in $B$ has degree
at least $\bar d(G)/4$ in $G[A,B]$.
Therefore, $\bar d(G)\le4f(1)$.

The function $f$ allows us to express the bipartite reduction
described above in terms of inequalities.
Since $\bar d(G)\le4f(1)$, it suffices
to bound $f(1)$. To this end, we first bound $f(1)$ in terms
of $f(D_0)$ for a sufficiently large $D_0$, and then establish
the inequality
\(
f(D)\le2r+f\left(D^{1+\frac1{2r}}\right)
\) for every   $D\ge D_0$.
By repeatedly applying this inequality until the argument
of $f$ exceeds $n$, we obtain the desired upper bound on
$f(1)$.

The following claim will be applied in the next two claims. In both applications, (i) yields
the desired inequality, while (ii) leads to a contradiction
by applying Lemmas~\ref{lem:biregular}
and~\ref{lem:sunflower}, respectively.

\begin{claim}\label{lem:reduction}
Let $D,R\ge1$ and let $\ell$ be a positive integer.
Suppose that $f(D)>\ell$.
Then either
\begin{enumerate}
\item[\rm (i)] $f(D)\le\ell+f(R)$; or
\item[\rm (ii)] there is a bipartite subgraph $H=G[A,B]$
with $|B|\ge D|A|>0$ and a family of at least $|B|/2$
stars in $H$, such that each star has its centre in $B$
and exactly $\ell$ leaves in $A$, the centres are distinct,
and each vertex in $A$ is a leaf of at most
$\lceil\ell R\rceil$ stars.
\end{enumerate}
\end{claim}

\begin{proof}
By the definition of $f(D)$, there are disjoint vertex
sets $A$ and $B$ such that $|B|\ge D|A|>0$ and
$d_H(v)\ge f(D)$ for every $v\in B$, where $H=G[A,B]$.
Choose a maximal family of stars satisfying the properties
in {\rm (ii)}, except  the requirement on the
number of stars. Let $k$ be the number of chosen stars.
If $k\ge |B|/2$, then {\rm (ii)} holds.

Suppose therefore that $k<|B|/2$.
Let $A'\subseteq A$ consist of the vertices that are leaves
of exactly $\lceil\ell R\rceil$ chosen stars, and let
$B'\subseteq B$ consist of the vertices that are not
centres of any chosen star.
Since the total number of leaves, counted with multiplicity,
is $\ell k$, we have
$\lceil\ell R\rceil|A'|\le\ell k$. Hence
\(
R|A'|
\le k<|B|-k=|B'|.
\)

By the maximality of the family of stars, every vertex in $B'$
has fewer than $\ell$ neighbours in $A\setminus A'$,
Since every vertex in $B'$ has degree at least $f(D)$
in $H$, it has more than $f(D)-\ell$ neighbours in $A'$.
In particular, since $f(D)>\ell$ and $B'\ne\emptyset$,
we have $A'\ne\emptyset$.
Together with $|B'|\ge R|A'|$, the definition of $f(R)$
applied to $G[A',B']$ yields $f(D)\le\ell+f(R)$.
Thus {\rm (i)} holds.
\end{proof}

Let $K$ be a sufficiently large absolute positive integer
and let
$m=2r\left\lceil\log({\log n}/{r})\right\rceil$.
The following claim shows that we can increase the ratio
of the sizes of the two parts from $1$ to $2^{Km}$
while losing at most $3K^2rm$ in the minimum degree
on the larger side.

\begin{claim}\label{c1}
    $f(1)\le3K^2rm+f(2^{Km})$.
\end{claim}
\begin{proof}
Since $f(2^{Km})\ge0$, we may assume that
$f(1)>3K^2rm$.
Apply Claim~\ref{lem:reduction} with
$(D,R,\ell)=(1,2^{Km},3K^2rm)$.
If {\rm (i)} holds, then the claim follows immediately.
Hence we may assume that {\rm (ii)} holds.
Let $k\ge |B|/2$
be the number of stars in the resulting family.

Let $H_0$ be the union of the chosen stars.
Then $e(H_0)=\ell k$.
Moreover, since $|A|\le |B|\le2k$,  $H_0$ has at
most $|A|+k\le3k$ vertices.
It follows that  the average
degree of $H_0$ is at least $2\ell/3$.
By the choice of the stars, the maximum degree of $H_0$ is at most
$\ell R=\ell 2^{Km}$.

Since the average
degree of $H_0$ is at least $2\ell/3$, successively deleting vertices
of degree less than $\ell/3$ from $H_0$ yields a nonempty
bipartite subgraph of minimum degree at least $\ell/3$.
Keeping exactly $\ell/3$ edges incident with each vertex
in its larger part, we obtain a bipartite graph $H$
with parts $X$ and $Y$, where $|Y|\ge|X|>0$.

Let $s=\ell/3=K^2rm$ and $\lambda=3\cdot2^{Km}$. Since $r,m\le2^m$ and $K$ is sufficiently large,
we have $2\le s=K^2rm\le2^{K-2+2m}\le2^{Km}\le\lambda$.
By construction, $d_H(y)=s$ for every $y\in Y$.
Since $|Y|\ge|X|$, we have $e(H)/|X|=s|Y|/|X|\ge s$.
Moreover, since $H$ is a subgraph of $H_0$, for every
$x\in X$ we have
\(
d_H(x)\le\Delta(H_0)
\le\ell 2^{Km}
=\lambda s
\le\lambda e(H)/|X|.
\)
Thus $H$ satisfies all the assumptions of
Lemma~\ref{lem:biregular}.

Furthermore, since $\log\lambda\le2Km$, we have
\(
{cs}/{\log\lambda}
\ge{cK^2rm}/{(2Km)}
={cKr}/{2}
\ge r
\)
.
Therefore, by Lemma~\ref{lem:biregular}, $H$ contains
an $r$-regular subgraph.
This contradicts our assumption on $G$.
\end{proof}

The next claim is the main step of the proof.
We show that the ratio of the sizes of the two parts
can be increased from $D$ to $D^{1+1/(2r)}$ while
losing at most $2r$ in the minimum degree on the
larger side.
As discussed in~\cite{CJMM}, a major obstacle
in their approach is that the size of the matchings
in their counting argument cannot be increased as
required. We overcome this obstacle by retaining $2r$
candidate leaves at each centre rather than fixing
$r$ leaves in advance. This allows us to count much
larger families of vertex-disjoint stars.
We then use an averaging argument to fix the leaves
at each centre while preserving sufficiently many
families.

\begin{claim}\label{c2}
For every $D\ge2^{Km}$, we have
$f(D)\le2r+f(D^{1+\frac1{2r}})$.
\end{claim}

\begin{proof}
We may assume that $f(D)>2r$.
Apply Claim~\ref{lem:reduction} with
$(D,R,\ell)=(D,D^{1+1/(2r)},2r)$.
If {\rm (i)} holds, then we are done.
Hence we may assume that {\rm (ii)} holds.
Write $a=|A|$ and $b=|B|$. Then we obtain a family of at least $b/2$
stars in $H=G[A,B]$, such that each star has its centre in $B$
and exactly $2r$ leaves in $A$, the centres are distinct,
and each vertex in $A$ is a leaf of at most
$\lceil2rD^{1+1/(2r)}\rceil$ stars.

Our aim is to find $r$  families of vertex-disjoint
stars in the original family of stars, each star having exactly $r$ leaves, such that the
sets of centres of these families are pairwise disjoint
and all the families cover the same set of leaves.
The union of these families would then be an $r$-regular
subgraph of $G$, a contradiction.

To this end, let $t=\lceil b/(12rD^{1+1/(2r)})\rceil$.
We first count ordered families of $t$ vertex-disjoint stars,
each obtained by choosing an original star and keeping
$r$ of its $2r$ leaves. 
Suppose that $j<t$ such stars have been selected.
Since each of their $jr$ leaves belongs to at most
$\lceil2rD^{1+1/(2r)}\rceil$ original stars, the total number
of selected leaves in the original stars
is at most $jr\lceil2rD^{1+1/(2r)}\rceil$.
Hence at most
$j\lceil2rD^{1+1/(2r)}\rceil
\le3jrD^{1+1/(2r)}<b/4$
original stars contain at least $r$ selected leaves.
These include all original stars with selected centres.
Since there are at least $b/2$ original stars, at least
$b/4$ of them have an unselected centre and at least $r$
unselected leaves. Thus there are at least $(b/4)^t$
ordered families of $t$ vertex-disjoint stars.

We next fix the leaves at each centre while preserving
as many of the counted families as possible.
For each original star, independently and uniformly
choose $r$ of its $2r$ leaves.
Since the stars in each counted family have distinct
centres, the probability that all its stars are preserved
is $\binom{2r}{r}^{-t}\ge4^{-rt}$.
By linearity of expectation, there is a choice of the
leaves preserving at least $(b/4^{r+1})^t$ ordered families.
Fix such a choice.

Since each preserved family covers exactly $rt$ vertices
of $A$, there are at most $\binom{a}{rt}$ possible sets
of leaves. By the pigeonhole principle, there exists a set
$W\subseteq A$ of size $rt$ such that at least
$(b/4^{r+1})^t/\binom{a}{rt}$ preserved ordered families
cover exactly $W$.

Let $\mathcal F$ be the family consisting of the sets of
centres of these ordered families.
Since each family consists of $t$ vertex-disjoint stars,
every $F\in\mathcal F$ is a $t$-subset of $B$.
Moreover, since the leaves at each centre are fixed,
each $F\in\mathcal F$ uniquely determines a family of
$t$ vertex-disjoint stars whose leaves partition $W$.
As these stars can be ordered in at most $t!$ ways,
we have
\[
|\mathcal F|\ge
\frac{(b/4^{r+1})^t}{t!\binom{a}{rt}}.
\]

To apply Lemma~\ref{lem:sunflower} to $\mathcal F$,
we need a sufficiently large lower bound on $|\mathcal F|$.
Since $b\ge Da$, $rt/a\ge D^{-1/(2r)}/12$,
$t!\le t^t$ and $\binom{a}{rt}\le(ea/(rt))^{rt}$,
we have
\[
\begin{aligned}
|\mathcal F|^{1/t}
\ge\frac{b}{4^{r+1}(t!\binom{a}{rt})^{1/t}}
\ge\frac{rD}{4(4e)^r}
\left(\frac{rt}{a}\right)^{r-1}\ge\frac{rD}{4(4e)^r}
\left(\frac1{12}D^{-\frac1{2r}}\right)^{r-1}
\ge\frac{r\sqrt D}{2^{8r}}.
\end{aligned}
\]
Since $D\ge2^{Km}$, $m\ge2r$ and
$\log(rt)\le\log n\le r2^{m/(2r)}\le2^m$, we have
$|\mathcal F|^{1/t}\ge r2^{(K/2-4)m}>\alpha r\log(rt)$
for sufficiently large $K$.
By Lemma~\ref{lem:sunflower}, there exist distinct
$F_1,\ldots,F_r\in\mathcal F$ such that
$F_i\cap F_j=S$ for some set $S$ and all $i\ne j$.

Since the leaves at each centre are fixed, the stars
centred at the vertices of $S$ are the same in all
$r$ families.
Removing these common stars from each family yields
$r$ families with pairwise disjoint sets of centres,
each covering the same set of $r(t-|S|)$ leaves.
Since $|S|<t$, these families are nonempty.
Their union is therefore an $r$-regular subgraph of $G$,
as desired.
\end{proof}

We now complete the proof by combining these two claims.
Starting with $D=2^{Km}$ and applying Claim~\ref{c2} repeatedly
$m$ times, we obtain
\(
f(2^{Km})
\le2rm+
f\left(2^{Km(1+\frac1{2r})^m}\right).
\)
By Bernoulli's inequality and  $m=2r\left\lceil\log({\log n}/{r})\right\rceil$, we have 
\[
Km\left(1+\frac1{2r}\right)^m=Km\left(1+\frac1{2r}\right)^{{2r}m/(2r)}
\ge Km\,2^{m/(2r)}
\ge\frac{Km}{r}\log n
>\log n,
\]
Therefore, $2^{Km(1+\frac1{2r})^m}>n$.
Since $f(D)=0$ for every $D>n$, we obtain
$f(2^{Km})\le2rm$.
Combining this with Claim~\ref{c1} and using
$\bar d(G)\le4f(1)$, we conclude that
\[
\bar d(G)
\le4f(1)
\le4\bigl(3K^2rm+f(2^{Km})\bigr)
\le4(3K^2+2)rm\le16(3K^2+2)r^2\log({\log n}/{r}).
\]
This completes the proof by taking
$C>16(3K^2+2)$.
\hfill$\square$

\section*{Acknowledgements}

Xiaolin Wang was supported by  the NSFC under grant number 12401447. 

The proof of the main theorem was obtained by GPT-6.3 Astra.
The authors carefully checked the proof and rewrote the paper
based on their own understanding.

\end{document}